\documentclass[11pt,twoside]{article}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,txfonts,indentfirst}
\usepackage[a4paper,textwidth=15cm,textheight=24.2cm,centering,headheight=14pt]{geometry}
\usepackage{microtype}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue,linktoc=all,hyperfootnotes=false]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\T}{\mathbb T}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\E}{\mathbb E}

\allowdisplaybreaks
\newcommand{\dd}{\,\mathrm d}
\newcommand{\one}{\mathbf 1}
\newcommand{\wk}{2,\infty}
\newcommand{\PP}{\mathbb P}
\newcommand{\F}{\mathbb F}

\newcommand{\dist}{\operatorname{dist}}

\hypersetup{pdftitle={Rearranged Fourier sums and the critical logarithmic weight},
pdfauthor={Ziming Wang},pdfsubject={Maximal partial sums and Weyl multipliers}}
\title{\bfseries Rearranged Fourier sums and\\the critical logarithmic weight}
\author{Ziming Wang\thanks{E-mail: \texttt{Zimingwang@bupt.edu.cn}.}}
\date{}
\begin{document}
\maketitle
\vspace{-2.8em}
\begingroup
\renewcommand\thefootnote{}
\endgroup
\begin{abstract}
For positive frequencies on the circle, the weight
$(\log n)^2(\log\log n)^\gamma$ guarantees almost everywhere convergence
under each rearrangement exactly when $\gamma>1$. At equality we construct
nonnegative coefficients of finite weighted square sum and a permutation
with unbounded partial sums almost everywhere. For every sufficiently large
$K$ we order the first $K$ frequencies and choose nonnegative coefficients
of unit Euclidean norm so that the maximal partial sum exceeds
$c\log K/\sqrt{\log\log\log K}$ on at least half the circle.
We use recursive binary matrices to align the peaks at different scales.
We also obtain lower bounds for equal coefficients and multi-frequency operators.
\end{abstract}
{\footnotesize\linespread{0.90}\selectfont
\let\contentsadd\addvspace
\renewcommand{\addvspace}[1]{\contentsadd{1.5pt}}
\tableofcontents}

\section{Introduction}
\subsection{Background and motivation}
Write $\T=\R/\Z$ with probability Haar measure and $e(x)=\exp(2\pi i x)$.
Given a permutation $\sigma$ of the positive integers, consider
$$
\sum_{j\ge1}a_{\sigma(j)}e(\sigma(j)x).
$$
Which positive nondecreasing weights $w$ guarantee almost everywhere convergence
for every coefficient sequence with $\sum_n w(n)|a_n|^2<\infty$ and every
$\sigma$? The exceptional null set may depend on both the sequence and the permutation.
Such a weight is called a UC-multiplier. If we impose instead the condition
$\sum_j w(j)|a_{\sigma(j)}|^2<\infty$, we obtain the definition of an RC-multiplier.
Thus UC attaches the weight to the frequency and RC to its position.
See Karagulyan \cite[Definitions~1.1 and~1.2]{K} for these two problems of
Ul'yanov. Our definitions also allow bounded weights. The RC convention in \cite{KKL,K2} allows any sequence of distinct
frequencies. We obtain the same criterion for both RC conventions.

The Menshov--Rademacher theorem gives the RC weight $\log^2(2+n)$ for every
orthonormal system. For UC, Orlicz proved sufficiency of
$w(n)=(\log n)^2\lambda(n)$ for large $n$ when $\lambda$ is nondecreasing and
$$
\sum_{n\ge3}\frac1{n\lambda(n)\log n}<\infty .
$$
Tandori proved that if the series diverges, some orthonormal system fails
to have this UC-multiplier. See \cite[Theorems~A and B]{K}.
The system in the converse may depend on the weight. For the trigonometric
system Karagulyan \cite[Corollaries~1.2 and 1.3]{K} excluded RC weights
$w(n)=o(\log n)$ and proved that $\sum_n1/(nw(n))<\infty$ is necessary for UC.
This last condition holds even at $w(n)=(\log n)^2$, leaving open the role
of the extra factor in Orlicz's condition for these frequencies.

The distinction between a second moment and a single level of a maximal
partial sum is important here. Among the permutations of the first $K$
frequencies, Karagulyan \cite[Theorem~1.1 and Corollary~1.1]{K} proved a
strong $L^2$ norm of order $\log K$ and a weak $L^2$ lower bound of order
$\sqrt{\log K}$. In \cite[p.~1708, Remark~1.2]{K} he asked whether
$O(\sqrt{\log K})$ is a uniform weak upper bound. The
\href{https://hexagonmath.org/abs/2612.09967v1}{first version of this paper}
answered this question negatively by obtaining the lower bound
$\log K/\sqrt{\log\log(10K)}$ up to an absolute constant.

Here we replace the double logarithm in the denominator by a triple logarithm. This change
affects the critical weight. In the necessary series in Section~\ref{weightssection},
substituting the former lower bound at $w(n)=(\log n)^2\log\log n$ gives
terms of order $j^{-2}$. Substituting the new bound gives terms of order
$1/(j\log j)$ and hence a divergent series. To make contributions from many different
frequency ranges add, we insert new terms at the prefixes where earlier
partial sums have maximal real part.

\subsection{Main results}
Set $\mathcal L(t)=1+\log\log\log(e^{e^e}+t)$ for $t\ge1$.
All weights below are positive and nondecreasing.

\begin{theorem}\label{uc}
Every UC-multiplier for the positive trigonometric frequencies satisfies
\begin{equation}\label{necessary}
\sum_{n\ge3}\frac{\log n}{nw(n)\mathcal L(n)}<\infty .
\end{equation}
If the series diverges, there are nonnegative coefficients with
$\sum_n w(n)|a_n|^2<\infty$ and a permutation for which the partial sums
are unbounded almost everywhere. In particular, a weight agreeing for all
large $n$ with $(\log n)^2(\log\log n)^\gamma$, $\gamma\in\R$, is a
UC-multiplier if and only if $\gamma>1$.
\end{theorem}

The sufficient direction for $\gamma>1$ is classical. For the finer scale
$(\log n)^2\log\log n\,\mathcal L(n)^\beta$ these tests leave the range
$0<\beta\le1$ undecided.

For a list $\xi=(\xi_1,\ldots,\xi_k)$ of distinct integer vectors in $\Z^d$
and coefficients $c=(c_1,\ldots,c_k)\in\C^k$, define
$$
M_{\xi,c}(x)=\max_{0\le s\le k}
\left|\sum_{j=1}^s c_j e(\xi_j\cdot x)\right|,
\quad
\|F\|_{\wk}=\sup_{\lambda>0}\lambda|\{|F|>\lambda\}|^{1/2}.
$$
Write $[K]=\{0,\ldots,K-1\}$. Over the orderings $\pi$ of $[K]$ set
$$
W(K)=\sup_{\pi,\ \|c\|_2=1}\|M_{\pi,c}\|_{\wk},
\quad P_q(K)=K^{-1/2}\max_\pi\|M_{\pi,\one}\|_q .
$$
We write $P_{2,\infty}$ for the weak norm with the same normalization.
Shifting all frequencies by one preserves every prefix modulus.
By Parseval, $W(K)$ is also the largest $L^2\to L^{2,\infty}$ operator norm
for the maximal rearranged Fourier sums on the first $K$ positive frequencies.

\begin{theorem}\label{main}
For all $K\ge2$,
\begin{equation}\label{bound}
G(K):=\frac{\log K}{\sqrt{\mathcal L(K)}}\lesssim W(K)\lesssim\log K .
\end{equation}
There are a permutation $\pi$ of $\{1,\ldots,K\}$ and a nonnegative vector
$c$ of Euclidean norm one such that
\begin{equation}\label{positive}
|\{x\in\T:M_{\pi,c}(x)>c_*W(K)\}|\ge1/2
\end{equation}
for an absolute $c_*>0$.
\end{theorem}

The stronger distributional conclusion \eqref{positive} requires a separate
amplification argument. In particular the largest $L^2\to L^1$ norm is
comparable to $W(K)$. The upper bound in \eqref{bound} follows from the
orthogonal maximal inequality proved in Section~\ref{finite}.

\begin{theorem}\label{rc}
A weight is an RC-multiplier if and only if $W(n)^2\lesssim_w w(n)$.
Sufficiency holds for every list of distinct positive frequencies.
If the bound fails, nonnegative coefficients and a permutation can be
chosen with finite position-weighted square sum and unbounded partial
sums almost everywhere. In particular every RC-multiplier satisfies
$$
\liminf_{n\to\infty}
\frac{w(n)\mathcal L(n)}{(\log n)^2}>0 .
$$
For $N_j=2^{2^j}$, $j\ge0$, suppose $w(N_{j+1})\lesssim_w w(N_j)$.
Then the UC criterion is
\begin{equation}\label{regular}
\sum_{j\ge0}\frac{W(N_j)^2}{w(N_j)}<\infty .
\end{equation}
\end{theorem}

The order of $W(n)$ remains undetermined. In particular, whether any
$w(n)=o(\log^2 n)$ suffices for RC, as discussed in \cite[Section~7]{KKL},
is equivalent to asking whether $W(n)=o(\log n)$.

Equal coefficients arise in Krause's multi-frequency Carleson problem
\cite[Section~5, Problem~7]{Krause} through a test consisting of equally
spaced modulations of a single function. Wang \cite[Theorem~1.2]{Wang}
obtained $P_1(K)\gtrsim(\log K)^{1/4}$. We give a larger lower bound
and track the dependence on the exponent near two.

\begin{theorem}\label{equalbound}
For $K\ge2$ one has
$$
P_1(K)\gtrsim\frac{(\log K)^{3/4}}{\sqrt{\mathcal L(K)}} .
$$
Uniformly for $4/3\le p\le2$, with $\theta=1/p-1/2$,
\begin{equation}\label{near}
P_p(K)\gtrsim\frac{G(K)}{\sqrt{1+\theta\sqrt{\log K}}}.
\end{equation}
\end{theorem}

To see why a matrix enters the finite estimates, consider a two-dimensional
sum ordered by slope. For each small $x>0$ in a suitable range its maximum
reaches size $L/x$ on a $y$-arc of length $x/2$. Multiplication by an
auxiliary function of conditional second moment one can bring these peaks
to a common height. Its modulus is $2^h$ with probability $4^{-h}$ and is
zero otherwise, where $h$ is the nullity of a binary matrix. We want $h$
to increase by one with each doubling of $x$. Independent bidiagonal
blocks achieve this for $m$ scales at a cost of order $m\log m$ in
dimension. A recursive matrix reduces the cost to $O(m\log\log(10m))$.
A bit may now affect many entries. The auxiliary Fourier expansion still
gives a single shift of the $x$-frequency for each auxiliary index.

\subsection{Organization}
Section~\ref{finite} compares finite maximal norms and proves \eqref{positive}.
Sections~\ref{matrices} and~\ref{transfer} give the matrix construction and
prove the lower bound in \eqref{bound}. Section~\ref{weightssection} proves
Theorems~\ref{uc} and~\ref{rc}. Section~\ref{equal} proves
Theorem~\ref{equalbound} and gives applications to multi-frequency
Carleson operators and fixed-height jumps. Appendix~\ref{sec:model}
determines the exact order of the weak norm in the independent block model.

\subsection{Notation}
We use the following conventions.
\begin{itemize}
\item All tori and finite groups carry probability Haar measure.
Subscripts on $\PP$ and $\E$ indicate which variables are averaged.
\item All logarithms are natural unless a base is indicated. We write
$A\lesssim B$ for $A\le CB$ with an absolute constant and $A\sim B$
for two-sided bounds. Subscripts indicate allowed dependence.
\item Binary matrices and dot products of binary vectors use $\F_2$.
Fourier indices are integer vectors with the usual scalar product.
\end{itemize}

\section{Comparing the maximal norms}\label{finite}
\subsection{Translations of a finite sum}
For any $k$ orthogonal functions $f_j\in L^2$ we have
\begin{equation}\label{mr}
\left\|\max_{s\le k}\left|\sum_{j\le s}f_j\right|\right\|_2
\lesssim\log(2k)\left(\sum_{j=1}^k\|f_j\|_2^2\right)^{1/2}.
\end{equation}
Indeed, pad the sequence with zeros to the next power of two and decompose
each prefix into at most one dyadic interval of each length. At a fixed
length the square function of all interval sums has squared norm
$\sum_j\|f_j\|_2^2$ by orthogonality. Summing over lengths proves
\eqref{mr}. This also bounds every normalized supremum below at fixed $K$.
We will use the equivalent norm
\begin{equation}\label{tweak}
\|f\|_{\wk}\le
\sup_{|E|>0}|E|^{-1/2}\int_E|f|\le 2\|f\|_{\wk}
\end{equation}
on probability spaces. For the first inequality take level sets, and for
the second integrate $\min(|E|,\|f\|_{\wk}^2/t^2)$ over $t>0$.

Karagulyan \cite[Lemma~9.1]{K} used translated copies on disjoint
frequency intervals to turn a weak estimate into a large value on a
set of positive measure. We first superpose copies on the same frequencies
and keep track of the coefficient sizes.

Suppose a list of $k$ terms satisfies $p=|\{M_{\xi,c}>\lambda\}|>0$.
With $R=\lceil1/p\rceil$ take independent uniform points $y_r$ on
$\T^d$ and independent random signs $\epsilon_r$, independent of the points.
Define
$$
b_j=R^{-1/2}c_j\sum_{r=1}^R\epsilon_r e(-\xi_j\cdot y_r).
$$
For each fixed $x$, with probability $1-(1-p)^R\ge1-e^{-1}$ at least one
translate has a prefix of modulus greater than $\lambda$. Choose the first
such translate and prefix using the points alone. Holding the other signs
fixed, the two values of this prefix for $b$ differ by more than
$2\lambda/\sqrt R$. Thus
\begin{equation}\label{boost}
\PP\{M_{\xi,b}(x)>\lambda/\sqrt R\}\ge(1-e^{-1})/2,
\quad
\E\|M_{\xi,b}\|_1\gtrsim\lambda\sqrt p ,
\end{equation}
where we integrated over $x$ and used $R\le2/p$.

\begin{lemma}\label{costs}
For costs $v_j>0$ let $E_v(c)=\sum_jv_j|c_j|^2$. If $E_v(c)\le1$,
there is a random nonnegative vector $a$ on the same list, with $E_v(a)\le1$
in every outcome, such that
\begin{equation}\label{weightprob}
\PP\{M_{\xi,a}(x)>c_0\lambda\sqrt p\}\ge c_1
\quad(x\in\T^d)
\end{equation}
for absolute constants $c_0,c_1>0$.
\end{lemma}
\begin{proof}
The vector in \eqref{boost} satisfies $\E E_v(b)=E_v(c)$ by sign
orthogonality. Set it to zero on $\{E_v(b)>16\}$, losing at most $1/16$
in the probability of success. Take uniformly one of the positive and
negative parts of the real and imaginary components, all four parts taken
nonnegative, and divide by four. The resulting energy is at most one.
By the triangle inequality, on each remaining success at least one choice
gives a maximum greater than $\lambda/(16\sqrt R)$. This gives
\eqref{weightprob} with $c_0=1/(16\sqrt2)$ and
$c_1=((1-e^{-1})/2-1/16)/4$. The distribution is independent of $x$.
\end{proof}

\subsection{A lower bound on half the circle}
\begin{proof}[Proof of \eqref{positive}]
Take a unit vector, an ordering and a level with
$\lambda\sqrt p\ge W(K)/2$. Applying Lemma~\ref{costs} with unit costs
and integrating first in $x$ shows that
$$
W(K)\sim A_2(K),\quad A_2(K)=\max_{\pi,\ \|c\|_2\le1}\|M_{\pi,c}\|_1 .
$$
The reverse bound follows from \eqref{tweak}. For $1\le m\le K$ split
$[K]$ into $\lceil K/m\rceil$ consecutive intervals of length at most $m$.
Every prefix induces a prefix on each interval. By modulation, padding
with zeros and Cauchy--Schwarz in the interval norms,
\begin{equation}\label{short}
A_2(K)\le \sqrt{\lceil K/m\rceil}\,A_2(m),\quad
W(K)\lesssim\sqrt{\lceil K/m\rceil}\,W(m).
\end{equation}

Fix $s=12$, so $(1-c_1)^s<1/2$ since $c_1>19/320$, and first take $K\ge s$.
Let $m=\lfloor K/s\rfloor$, so $W(m)\gtrsim W(K)$ by \eqref{short}.
On $\{1,\ldots,m\}$ use a fixed order and unit vector with
$\lambda\sqrt p\ge W(m)/2$. Concatenate $s$ copies of the order on
successive intervals of length $m$. In each copy draw the nonnegative
vector in Lemma~\ref{costs} independently and multiply it by $s^{-1/2}$.
Append any unused frequencies with zero coefficients. The total squared
norm is at most one. The frequency translation in each copy contributes
only a common modulation to increments measured from its start.
Thus at each $x$ the probability of an increment greater in modulus than
$c_0 W(m)/(2\sqrt s)$ is at least $1-(1-c_1)^s>1/2$.
One of the two global partial sums defining this increment exceeds half
that height in modulus. Fubini gives one nonzero vector with the desired
measure, and normalizing it can only increase the height.
For $K<s$ a single coefficient suffices after decreasing $c_*$.
\end{proof}

\subsection{Bounded coefficients}
Define $F_q(K)$ as the supremum of $k^{-1/2}\|M_{\xi,c}\|_q$ over
$k\le K$, distinct integer vectors in any dimension and $|c_j|\le1$.
Use $F_{2,\infty}$ for the weak version.

\begin{proposition}\label{compare}
For $K\ge2$ and $1\le q<2$,
$$
P_1(K)\sim_q P_q(K)\sim_q P_{2,\infty}(K),\quad P_2(K)\sim W(K).
$$
Replacing any of these $P$ by the corresponding $F$ preserves these
comparisons. Moreover, for every such list and arbitrary coefficients,
\begin{equation}\label{any}
\|M_{\xi,c}\|_{\wk}\lesssim W(K)\|c\|_2 .
\end{equation}
\end{proposition}

Apply \eqref{boost} with $|c_j|\le1$. Conditionally on the translations,
$\PP(|b_j|>t)\le4\exp(-t^2/4)$. Indeed each component has exponential
moment bounded by $\exp(u^2/2)$ at $u\in\R$ by $\cosh v\le\exp(v^2/2)$,
and we test both signs at height $t/\sqrt2$. For $z\in\C$,
\begin{equation}\label{layer}
z=\sum_{\omega\in\{1,-1,i,-i\}}\omega
\int_0^\infty \one_{\Re(\bar\omega z)>t}\dd t .
\end{equation}
Every subset here inherits the order of the original list. Its expected
cardinality is at most $k\min(1,4e^{-t^2/4})$. The triangle inequality,
Tonelli's theorem and Jensen's inequality for the square root give
$$
\E\|M_{\xi,b}\|_1\le
4 F_1(K)\sqrt k\int_0^\infty \min(1,2e^{-t^2/8})\dd t .
$$
Taking the supremum in \eqref{boost} proves $F_{2,\infty}(K)\lesssim F_1(K)$.
Integrating $\min(1,\|f\|_{\wk}^2/t^2)$ against $qt^{q-1}\dd t$ gives
$\|f\|_q\lesssim_q\|f\|_{\wk}$ for $1\le q<2$.

\subsection{Compression and repetition}
Take $q=1$ or $2$, and choose a list of length $k\le K$ and coefficients
of modulus at most one with $\|M_{\xi,c}\|_q\ge F_q(K)\sqrt k/2$.
Let $m=Ck$ with $C=4096$.
For a uniform $\alpha\in\T^d$ set $b_j=\lfloor m\{\xi_j\cdot\alpha\}\rfloor$,
where braces denote fractional part. The probability that two
given values coincide is at most $2/m$ since a nonzero character
is uniform. Delete all indices involved in collisions. Each index
is deleted with probability at most $2(k-1)/m\le 2/C$ by a union
bound. The expected number deleted is therefore at most $2k/C$.
Fix $\alpha$ so that the surviving set $J$ misses at most $2k/C$ indices.
Define
$$
H(x,t)=\max_{s\le k}
\left|\sum_{j\le s,\ j\in J} c_j e(\xi_j\cdot x+b_jt)\right|.
$$
If $t=(a+u)/m$ for an integer $0\le a<\lfloor\delta m\rfloor$ and
$0\le u\le\delta=1/128$, then
$|b_jt-a\{\xi_j\cdot\alpha\}|\le2\delta$.
Apply $F_q(K)$ separately to the coefficient error of modulus at
most $4\pi\delta$ on $J$ and to the deleted list. We get
$$
\|H(\cdot,t)-M_{\xi,c}(\cdot+a\alpha)\|_q
\le (4\pi\delta+\sqrt{2/C})F_q(K)\sqrt k .
$$
The factor in parentheses is less than $1/4$. These $t$ occupy measure at least $\delta^2/2$. By Fubini there is
a fixed $x$ for which $\|H(x,\cdot)\|_q\gtrsim F_q(K)\sqrt k$.

To compare lists of different lengths take $D=\lfloor CK/m\rfloor$.
For each $j\in J$ in order, use the entire group
$b_j+rm$, $0\le r<D$, with coefficients $c_j e(\xi_j\cdot x)\epsilon_r$.
Use the same independent signs $\epsilon_r$ in every group.
All frequencies are distinct in $[CK]$. At group endpoints the
maximum is $H(x,t)|\sum_r\epsilon_r e(rmt)|$.
For fixed $t$ the sign sum has second moment $D$ and fourth
moment at most $3D^2$, by pairing indices in the expansion. Interpolation
between $L^1$ and $L^4$ in the signs gives a first moment at least
$\sqrt{D/3}$. Integrating its $q$th moment against $H(x,t)^q$ therefore
gives a choice of signs with norm at least $c\sqrt D\|H(x,\cdot)\|_q$. By \eqref{layer}, now integrated only
up to one, an all-one sublist retains at least one quarter of this
norm. Append the missing frequencies. Since $Dk\ge K/2$, we have
$F_q(K)\lesssim P_q(CK)$. Splitting $[CK]$ into $C$ intervals by
frequency and modulating their induced lists gives
$P_q(CK)\le\sqrt C P_q(K)$. This gives $F_q(K)\lesssim P_q(K)$ for
$q=1,2$. For $1\le q<2$, we now have
$$
P_1(K)\le P_q(K)\le F_q(K)\lesssim_q F_{2,\infty}(K)
\lesssim F_1(K)\lesssim P_1(K).
$$
Also $P_1(K)\le2P_{2,\infty}(K)\le2F_{2,\infty}(K)$ by \eqref{tweak}.

\subsection{Transposition on the cyclic group}
Let $4/3\le p\le2$, $r=p/(p-1)$ and
$\theta=1/p-1/2=1/2-1/r$. Define
$$
B_r(K)=\sup_{1\le k\le K,\ \xi,\ \|c\|_r\le1}
k^{-\theta}\|M_{\xi,c}\|_1,
$$
allowing distinct integer frequencies in arbitrary dimension.
Write $B_r^w$ for the same quantity with weak $L^2$ in place of
$L^1$. We prove, uniformly in this range,
\begin{equation}\label{transpose}
B_r^w(K)\sim B_r(K)\sim P_p(K).
\end{equation}
For the vector $b$ in \eqref{boost},
the same fourth moment bound gives
$\E|b_i|^r\le 3^{r/4}|c_i|^r$ for $2\le r\le4$. Hence
$\E\|b\|_r\le3^{1/4}\|c\|_r$, so
$\lambda |\{M_{\xi,c}>\lambda\}|^{1/2}\lesssim k^\theta B_r(K)\|c\|_r$
by \eqref{boost}. This proves $B_r^w(K)\lesssim B_r(K)$, with the
reverse inequality from \eqref{tweak}.

Write $A_r(K)=\max_{\pi,\|c\|_r\le1}\|M_{\pi,c}\|_1$ on $[K]$.
Choose a list with $\|c\|_r\le1$ and
$\|M_{\xi,c}\|_1\ge k^\theta B_r(K)/2$ and repeat the compression
argument with $C=2^{18}$.
The expected $r$th power of the deleted norm is at most $2/C$.
For either sublist of length $h\le k$, the definition of $B_r$ gives
a factor $h^\theta\le k^\theta$. Fix a rotation with the stated
deletion bound. The errors from deletion and
phase approximation cost at most
$((2/C)^{1/4}+4\pi/128) k^\theta B_r(K)$, which is less than
$k^\theta B_r(K)/4$. Repetition of the compressed list uses an
additional coefficient factor $D^{-1/r}$. Its integral gains a
factor at least $cD^\theta$. Appending zero coefficients and
using $Dk\ge K/2$ gives $B_r(K)\lesssim (CK)^{-\theta} A_r(CK)$.
Splitting by frequency into $C$ intervals and using H\"older gives
$A_r(CK)\le C^{1-1/r} A_r(K)$. Hence
$B_r(K)\sim K^{-\theta}A_r(K)$.

Write a superscript $c$ for the versions on the grid $t/K$, $t\in[K]$,
with probability measure. Denote by $P_p^{\rm ph}$ the version of
$P_p$ allowing coefficients of modulus at most one.
We have the exact identity
\begin{equation}\label{cyclic}
K^{-\theta} A_r^c(K)=(P_p^{\rm ph})^c(K).
\end{equation}
Select the prefix length $s_t$ and a phase $|g_t|\le1$ at each
grid point. Dualizing in the coefficient vector gives
$$
A_r^c(K)=\frac1K\sup_{\pi,s,g}
\left(\sum_{j=1}^K
\left|\sum_{t:s_t\ge j}g_t e(\pi(j)t/K)\right|^p\right)^{1/p}.
$$
Order $t$ by decreasing $s_t$. The inner sums are prefixes in that
order. Conversely, for a given order of $t$ and coefficients $g_t$,
choose a maximizing prefix length for every output frequency.
Order the output frequencies by decreasing length. For each $t$,
the set of output indices whose prefixes use $t$ is now an initial
interval, recovering $s_t$. The factor $K^{-1/2-1/p}=K^{-1-\theta}$
on the right in \eqref{cyclic} gives the identity.

For both norms the circle is bounded by the grid by integrating over
translates of the grid and absorbing phases into the coefficients.
Conversely choose a smooth compactly supported $\chi$ equal to one on
$[-1,1]$, and let $k_K(y)=\sum_{h\in\Z}K\check\chi(K(y+h))$, where
$\check\chi(y)=\int_\R\chi(t)e(yt)\dd t$. Since $\widehat k_K(j)=\chi(j/K)$
by periodization, every prefix polynomial is reproduced by this kernel.
For the maximal modulus $M$ and $1\le q\le2$,
$$
\frac1K\sum_{t=0}^{K-1}M(t/K)^q
\le\|k_K\|_1^{q-1}\int_\T M(x)^q
\frac1K\sum_{t=0}^{K-1}|k_K(t/K-x)|\dd x
\lesssim\|M\|_q^q
$$
since $\|k_K\|_1\le\|\check\chi\|_1$ and the averaged kernel is bounded by
$\sup_v\sum_{j\in\Z}|\check\chi(j-v)|<\infty$. Finally $P_p^{\rm ph}\le4P_p$ by \eqref{layer}
and appending missing terms. This proves \eqref{transpose}.
At $r=2$ we have $B_2^w(K)\sim A_2(K)\sim W(K)$. In particular
\eqref{any} follows directly from the definition of $B_2^w$. This
completes the proof of Proposition~\ref{compare}.

\section{An affine matrix with prescribed rank losses}\label{matrices}

We use the row deficiency of a binary matrix $U$, defined by
$\rho(U)=\#\{\text{rows of }U\}-\operatorname{rank}_{\F_2} U$.
It is additive under rectangular direct sums. We first build a
matrix whose deficiency counts completed intervals of scales.
Within the interval containing the scale under consideration, a
smaller matrix continues the count. A random perturbation restores
full row rank to this smaller matrix once the interval is complete.

\begin{theorem}\label{matrix}
Let $m$ be a sufficiently large integer and set
$B=2^m$, $D=\lceil m\log\log(10m)\rceil$. There are deterministic
integers $0\le h_0\le d_0$, $d_1\ge1$ with $d_0+d_1\lesssim D$,
labels $j_\ell\in\{1,\ldots,m\}$ for $1\le\ell\le d_1$, and a set
$$
\mathcal K\subset\{0,\ldots,\lfloor m/2\rfloor\},
\quad |\mathcal K|\ge m/3,
$$
with the following property. Take independent uniform variables
$z_\ell\in\T$ and $\nu_\ell\in\{0,\ldots,2^{m-j_\ell}-1\}$ and set
$$
b(u)=\one_{[1/2,1)}(\{u\}),\quad
\delta_\ell(x)=b(z_\ell+x\nu_\ell)+b(z_\ell)\quad\text{in }\F_2 .
$$
Here $\{u\}$ denotes the fractional part.
There exist random $d_0$ by $d_0$ matrices $A_0,\ldots,A_{d_1}$
over $\F_2$, jointly independent of $(z,\nu)$, for which
$$
A=A_0+\sum_{\ell=1}^{d_1}\delta_\ell(x)A_\ell,\quad
h=d_0-\operatorname{rank}_{\F_2}A
$$
satisfy, with the absolute constant $n_0=2^{32}$,
\begin{equation}\label{matrixprob}
\PP\{|h-h_0-k|\le n_0\}\ge 3/4
\quad (k\in\mathcal K,\quad 2^k/B\le x<2^{k+1}/B).
\end{equation}
The probability includes the coefficient matrices and is taken
separately for each fixed $x$.
\end{theorem}

\subsection{A fixed loss for every nonzero input}
We need a block in which many different bits can produce the same
rank loss, even when several of them are nonzero.

\begin{lemma}\label{matrixblock}
Let $c=16$, $r\ge4$, $q=2^r$ and $L=rq$. There is a binary square
matrix $J$ of order $2cL$, affine in $cr$ bits, with $\rho(J)=0$
at the zero input and $\rho(J)=L$ at every other input.
\end{lemma}

\begin{proof}
Over $E=\F_{2^{2r}}$, index the coordinates of $E^q$ by
$a\in\F_2^r$. For $w\in\F_2^r$ take the diagonal matrix
$P(w)$ with entries $1+a\cdot w$ in the prime field. Thus $P(0)=I$
and for $w\ne0$ exactly $q/2$ coordinates survive.

Choose $c$ disjoint ordered sets of $q$ points each in $E$, possible
since $cq\le q^2$. Let $V_i$ take the coefficients of a polynomial
of degree less than $q$ to its values on set $i$. These maps are
invertible. For $i\ne j$ every square submatrix of $V_iV_j^{-1}$
is invertible. Indeed, a nonzero kernel vector for a submatrix of
order $s$, extended by zero outside its selected columns, would
specify the values of a nonzero polynomial on set $j$. This
polynomial would vanish at the other $q-s$ points of set $j$ and
at the $s$ selected points of set $i$, giving $q$ distinct roots.

Write the input as $w_1,\ldots,w_c$ in groups of $r$ bits.
For unknowns $x_i\in E^q$ use the square system
\begin{equation}\label{matrixchain}
x_{i+1}=V_{i+1}V_i^{-1}P(w_i)x_i\quad(1\le i<c),
\quad P(w_c)x_c=0 .
\end{equation}
The first $c-1$ equations determine $x_2,\ldots,x_c$ from $x_1$.
Consider the resulting map from $x_1$ to $P(w_c)x_c$. If all the
inputs vanish, this map is invertible. Otherwise its image just
after the first nonidentity projection is the entire surviving
coordinate space of dimension $q/2$. Between successive nonidentity
projections at $j<i$, the changes of coordinates telescope to
$V_iV_j^{-1}$. The submatrix on the surviving columns at $j$ and
rows at $i$ is invertible by the preceding argument. Thus the
image again fills the surviving coordinate space. All subsequent
invertible changes of coordinates preserve its dimension.
The system therefore has nullity $0$ or $q/2$ over $E$ as asserted
by these two cases.

Use the coefficient matrix of the full system \eqref{matrixchain},
retaining the intermediate unknowns. Each entry is affine in the
bits. Expanding each coordinate in a fixed binary basis of $E$
preserves this affinity, since multiplication by a field element
depends linearly on that element over $\F_2$. The order becomes
$2rcq=2cL$ and the nonzero nullity becomes $2r(q/2)=L$.
For a square matrix nullity equals row deficiency.
\end{proof}

\subsection{The recursive construction}
We now prove Theorem~\ref{matrix}. All intervals below have integer
endpoints and include their left endpoint only. Start with $[0,m)$.
To each interval of length $n$ we assign a rectangular matrix with
at least as many columns as rows. For $n<n_0$ take the empty
matrix. Otherwise choose the largest integer $r$ with
$L=r2^r\le\sqrt n$. Then $r\ge4$ and
\begin{equation}\label{matrixlength}
\sqrt n/3<L\le\sqrt n,\quad \log_2 n<4r.
\end{equation}
Indeed $\sqrt n<(r+1)2^{r+1}<3L$ and
$2(r+1)+2\log_2(r+1)<4r$ for $r\ge4$.
Starting at the left endpoint, take $\lfloor n/L\rfloor$
consecutive children of length $L$ and leave the final remainder
unused.

For each child take two blocks. The first is $J$ of
Lemma~\ref{matrixblock} with $t=16r$ new bits, all labelled by
the child's right endpoint. For the second, recursively form the
child's own $a$ by $s$ matrix $U$, with $a\le s$, and take
\begin{equation}\label{matrixreset}
[\,U\ \ 0_{a\times t}\,]+\sum_{i=1}^t\eta_i M_i .
\end{equation}
The $\eta_i$ are a further $t$ new bits with the same label.
Each $M_i$ is uniform among binary $a$ by $(s+t)$ matrices.
All such matrices throughout the construction are mutually
independent and independent of all the variables defining the bits.
Every new bit uses a separate pair $(z_\ell,\nu_\ell)$, including
bits with a common label.

When $\eta=0$, the second block has deficiency $\rho(U)$.
Condition on all the bits and on all matrices used inside $U$.
For $\eta\ne0$ at least one independent uniform summand remains,
so \eqref{matrixreset} is uniform under this conditioning.
For each nonzero row combination the probability that it vanishes
is $2^{-(s+t)}$. The probability of positive deficiency is therefore
at most $(2^a-1)2^{-(s+t)}\le2^{-t}$. This also holds for $a=0$.

Take the rectangular direct sum of both blocks over the children.
All entries remain affine in the bits, since \eqref{matrixreset}
adds matrices with fixed coefficients once the $M_i$ are chosen.
At zero input the matrix has full row rank by induction.
The number of rows, columns and bits added at a node, excluding
the children's own matrices, has sum at most
$$
\lfloor n/L\rfloor (4cL+3t)\le67n .
$$
The last inequality uses $2^r\ge16$. Intervals at each depth
are disjoint, and the child length is at most the square root of
the parent length. There are at most $1+\log_2\log_2 m$ depths
with nonempty constructions. Thus the total cost is $O(D)$.
The random coefficients $M_i$ require no additional input bits.

Only at the root do we append zero rows to obtain a square matrix.
Let $d_0$ be its order, $h_0$ the number of appended rows and
$d_1$ the number of bits. These integers depend only on the tree.
The row deficiency increases by exactly $h_0$ at this last step.
Collecting the constant and linear terms gives the matrices in
Theorem~\ref{matrix}.

\subsection{Scales away from the endpoints}
For each node of length $n\ge n_0$ set
$\omega(n)=\lceil8\log_2 n\rceil$. Retain an integer $k$ in this node
only if it lies in a child and its distance from each endpoint
of that child is at least $\omega(n)$. Repeat in the child until a leaf
is reached. Let $\mathcal K$ be the retained integers in
$[0,\lfloor m/2\rfloor]$.

At one node the fraction discarded, including the remainder, is
at most
$$
\frac Ln+\frac{2\omega(n)}L\le50n^{-1/2}\log_2 n .
$$
All nodes at a given depth have the same length. Counting backwards
from the last depth with $n\ge n_0$, at depth number $i=0,1,\ldots$
this common length is at least $n_0^{2^i}$ by \eqref{matrixlength}.
Since $n^{-1/2}\log_2 n$ decreases in this range and each depth
has total length at most $m$, the total fraction lost from $[0,m)$ is
at most
$$
\sum_{i\ge0}1600\cdot 2^i\,2^{-16\cdot2^i}<1/32 .
$$
The ratio of consecutive terms is at most $2^{-15}$.
Restricting to the first half leaves at least $m/3$ integers.

\subsection{The rank along a retained path}
Fix $k\in\mathcal K$ and $2^k/B\le x<2^{k+1}/B$. For a bit with
label $j$ write $R=2^{m-j}$ and $f(u)=2\operatorname{dist}(u,\Z)$.
The measure of the symmetric difference of a half-circle and its
translate by $u$ is $f(u)$. Hence the probability of a nonzero bit
is $R^{-1}\sum_{v=0}^{R-1}f(vx)$. As $f$ is $2$-Lipschitz, this
average differs from $(Rx)^{-1}\int_0^{Rx}f(u)\dd u$ by at most
$2x$. The latter average is at least $\lfloor Rx\rfloor/(2Rx)$.
Consequently at a node of length $n$ on the path,
\begin{align*}
j\le k-\omega(n)&\quad\Longrightarrow\quad
\PP\{\delta_\ell(x)=1\}\ge1/4,\\
j\ge k+\omega(n)&\quad\Longrightarrow\quad
\PP\{\delta_\ell(x)=1\}\le 2^{1-\omega(n)} .
\end{align*}
In the first line $Rx\ge2^{\omega(n)}$ and $x\le2^{1-m/2}$.
In the second, use $f(vx)\le2vx$ and $Rx\le2^{1-\omega(n)}$.

Call the child containing $k$ the current child. For every earlier
child require a nonzero input to its first block, a nonzero vector
$\eta$ and full row rank in \eqref{matrixreset}. Its endpoint has
label at most $k-\omega(n)$. Independence of the bits for fixed $x$ and
the conditional estimate for \eqref{matrixreset} give failure
probability at most $2(3/4)^t+2^{-t}$ per earlier child. No conditions
are imposed on the bits inside those children.

For the current and all later children require both groups of
endpoint bits to vanish. In each strictly later child also require
all internal bits to vanish. These labels are at least $k+\omega(n)$.
The total number of bits in the subtree rooted at this node is
at most $2n(1+\log_2\log_2 n)$, since each node adds
$2t\lfloor n/L\rfloor\le2n$ bits at its own scale.
By the union bound, the probability of failure at this node is at most
$$
n\left(2(3/4)^{16r}+2^{-16r}\right)
+4n^{-7}(1+\log_2\log_2 n)\le 4n^{-3/5}.
$$
Indeed $16r>4\log_2 n$ and $4\log_2(4/3)>8/5$.
Summing backwards along the path gives at most
$4\sum_{i\ge0}n_0^{-(3/5)2^i}<1/4$.
This sum needs no independence between depths.

On success each earlier child contributes exactly $L$ by the
lemma and the full row rank of its second block. Later children
contribute zero by the zero-input property. The current child
contributes precisely the deficiency of its own recursive matrix.
Thus before the zero rows are added, the deficiency is the sum
of the lengths of all earlier siblings along the path. This sum
is the left endpoint of the final leaf. Its distance from $k$ is
less than $n_0$, proving \eqref{matrixprob} and completing the proof
of Theorem~\ref{matrix}.

\section{A common level for the maximal sums}\label{transfer}

\subsection{The character sum}
We now make the auxiliary factor using the affine
matrix of Theorem~\ref{matrix}. Retain the parameters $m$, $B=2^m$,
$D=\lceil m\log\log(10m)\rceil$, $d_0,d_1\lesssim D$ and the fixed
integer $h_0$ of that theorem. Write the matrix as
$$
A=A_0+\sum_{\ell=1}^{d_1}\delta_\ell A_\ell,\quad
\delta_\ell=b(z_\ell+x\nu_\ell)+b(z_\ell)\quad\text{in }\F_2 .
$$
Here $b(w)=\one_{[1/2,1)}(\{w\})$, with braces denoting fractional part.
Set $\epsilon(w)=(-1)^{b(w)}$. For $p,r\in\F_2^{d_0}$ let
$g_\ell(p,r)$ be the representative in $\{0,1\}$ of $p^{\mathsf T}A_\ell r$.
Take two further independent uniform variables $u,v\in\T^{d_0}$,
independent of $z,\nu$ and the coefficient matrices. Applying $b$
coordinatewise, define
$$
H_x(u,v,z)=2^{-d_0}\sum_{p,r\in\F_2^{d_0}}
(-1)^{p\cdot b(u)+r\cdot b(v)+p^{\mathsf T}A_0r}
\prod_{\ell=1}^{d_1}\epsilon(z_\ell+x\nu_\ell g_\ell(p,r)).
$$

Fix $x$ and condition on $z,\nu$ and all $A_\ell$, including $A_0$.
Factoring out $\prod_\ell\epsilon(z_\ell)$ leaves the sign with
bilinear term $p^{\mathsf T}Ar$. This step uses only affinity in the
bits, so one bit may affect many entries. Summing over $p$ imposes
$Ar=b(u)$. With $h=d_0-\operatorname{rank}A$, the probability of
solubility is $2^{-h}$. When the equation is soluble, summation over
its affine space of solutions has modulus $2^h$ if $b(v)$ annihilates
the kernel and zero otherwise. The former event has conditional
probability $2^{-h}$. We have proved
\begin{equation}\label{tranklaw}
|H_x|\in\{0,2^h\},\quad \PP_{u,v}(|H_x|=2^h)=4^{-h}.
\end{equation}

In particular the conditional second moment is one.

Let $\mathcal K$ denote the good scales in Theorem~\ref{matrix}.
For $k\in\mathcal K$ and $x\in I_k=[2^k/B,2^{k+1}/B)$,
the event $|h-h_0-k|\le n_0$ has probability at least $3/4$.
On this event $2^h$ is between $2^{-n_0-1}2^{h_0}Bx$ and
$2^{n_0}2^{h_0}Bx$. Averaging \eqref{tranklaw} gives, with all
random choices included,
\begin{equation}\label{tlevel}
\PP\{|H_x|\ge c\,2^{h_0}Bx\}\gtrsim(2^{h_0}Bx)^{-2}.
\end{equation}

\subsection{Ordering by slope}
Let $d_-=B^2$, $d_+=B^2 2^D$ and $L_*=\sum_{d=d_-}^{d_+}1/d\sim D$.
Integral comparison gives $D\log 2\le L_*\le D\log 2+B^{-2}$.
For $0\le t\le1$ consider
\begin{equation}\label{slope}
T_t(x,y)=\sum_{d=d_-}^{d_+}\frac{e(dy)}d
\sum_{1\le n\le td}e(nx).
\end{equation}
Ordering the pairs $(n,d)$ by increasing $n/d$ realizes each $T_t$
as a prefix ending after all ties at a slope.
For $1/B\le x\le1/8$ and $1/4\le t\le3/4$,
$$
(1-e(x))T_t(x,-tx)
=e(x)\sum_{d=d_-}^{d_+}\frac{e(-tdx)}d
-\sum_{d=d_-}^{d_+}\frac{e((1-\{td\})x)}d .
$$
Since $x/4\le tx\le3x/4$, all unweighted partial sums of $e(-tdx)$
are $O(1/x)$. Summation by parts gives
$O(1/(B^2 x))$ for the first term. The real part of the last sum
is at least $L_*/\sqrt2$, since each argument lies in $[0,\pi/4]$.
As $|1-e(x)|\le 2\pi x$ and $B^2x\ge B$, we obtain
\begin{equation}\label{peak}
|T_t(x,-tx)|\gtrsim L_*/x .
\end{equation}
For each $x$ in the indicated range the corresponding $y=-tx$
fill an arc of length $x/2$.

Since $k\le\lfloor m/2\rfloor$, every $I_k$ in \eqref{tlevel} lies
in this range for large $m$. Integrating first over the arcs in $y$
and then over the disjoint $I_k$ gives
$$
\E_{\nu,(A_\ell)}
\left|\left\{\max_t|H_xT_t(x,y)|\ge c\,2^{h_0}B L_*\right\}\right|
\gtrsim \frac{1}{4^{h_0}B^2}
\sum_{k\in\mathcal K}\int_{I_k}\frac{\dd x}{x}
\gtrsim \frac{m}{4^{h_0}B^2}.
$$
The measure inside the expectation is in $x,y,u,v,z$.
All maxima are measurable since there are only finitely many distinct slope prefixes. We may now
fix the integer shifts and coefficient matrices to retain at least the
average measure. Testing at half the displayed height yields
\begin{equation}\label{tbig}
\left\|\max_t|H_xT_t(x,y)|\right\|_{\wk}
\gtrsim L_*\sqrt m .
\end{equation}
In particular, the factor $2^{h_0}$ in the level cancels the
factor $2^{-h_0}$ from the square root of the measure.

\subsection{Fourier indices and truncation}
The squared moduli of the Fourier coefficients of $\epsilon$ form
the probability distribution $Q$ on $\Z$ given by $Q(j)=4/(\pi^2j^2)$
for odd $j$ and $Q(j)=0$ otherwise. Indeed $\widehat\epsilon(j)=2/(\pi i j)$
at odd $j$ and vanishes at every even $j$.
In the $u,v,z$ expansion of $H_x$ a nonzero coefficient at
$\lambda=(\alpha,\beta,\gamma)$ determines the two binary vectors,
since $p_i=\one_{\alpha_i\ne0}$ and $r_i=\one_{\beta_i\ne0}$.
Consequently this coefficient has the form
$$
h_\lambda e(\tau_\lambda x),\quad
\tau_\lambda=\sum_{\ell=1}^{d_1}\gamma_\ell\nu_\ell g_\ell(p,r).
$$
Write $\delta^{(0)}$ for the point mass at zero.
Under the law $|h_\lambda|^2$, the $2d_0$ coordinates in $\alpha,\beta$
have law $(\delta^{(0)}+Q)/2$, the $d_1$ coordinates in $\gamma$ have
law $Q$, and all coordinates are independent. Indeed the squared
prefactor is $2^{-2d_0}$ and all the shifts act by phases.
The negative logarithm of this product law is a sum of independent
variables of bounded second moment, since
$\sum_{j\ge1}j^{-2}\log^2(2j)<\infty$. Thus for its mean $A_H$ we have
\begin{equation}\label{tvar}
A_H=O(D),\quad
\sum_\lambda |h_\lambda|^2
(-\log |h_\lambda|^2-A_H)^2\lesssim D .
\end{equation}
Sums containing logarithms of coefficients omit their zero terms.

The group $(n,d)$ in $H_xT_t$ has frequencies
$(n+\tau_\lambda,d,\lambda)$ and coefficients $h_\lambda/d$.
Each frequency recovers $n,d,\lambda$, even if distinct $\lambda$
give the same shift. The groups are orthogonal and the total squared
coefficient norm is $\sum_d d\cdot d^{-2}\sum_\lambda|h_\lambda|^2=L_*$.

We need a truncation estimate for this sum and for its modification
in Section~\ref{equal}. If the discarded frequencies have total squared norm
$O(L_*/D)$, combine their terms within each $(n,d)$ into one $L^2$
function. The discarded groups remain orthogonal. The
Menshov--Rademacher inequality for at most $d_+^2$ groups gives
$$
\left\|\max_t|\text{discarded sum up to slope }t|\right\|_2
\lesssim\log(2d_+^2)\sqrt{L_*/D}\lesssim D=o(L_*\sqrt m).
$$
Here $\log d_+=(2m+D)\log 2\lesssim D$ and $L_*\sim D$. The group sums
may have infinite expansions, since they converge in $L^2$ and
\eqref{mr} is applied to a finite list of groups. The pointwise maximum
for the full sum is bounded by the sum of the retained and discarded
maxima. Applying \eqref{tweak} and the strong bound for the error shows
that the retained maximum still satisfies \eqref{tbig} up to a constant.

Discard the terms with $-\log|h_\lambda|^2>A_H+D$.
By \eqref{tvar} their total squared norm is $O(L_*/D)$.
There remain at most $d_+^2\exp(A_H+D)\le\exp(C_0D)$ terms.
Ordering them by slope with any order within ties preserves the
required group endpoints. Using \eqref{any}, we obtain
$$
L_*\sqrt m\lesssim W(K)\sqrt{L_*},
\quad K\ge\exp(C_0D).
$$
We may enlarge $C_0$ by an absolute factor below. For each sufficiently
large $K$ choose the largest integer $m$ with $C_0 D\le\log K$.
Successive values of $D$ have bounded ratio, so $D\sim\log K$ and
$\log m\sim\log\log K$ since $m\le D\lesssim m^2$. Consequently
$\log\log(10m)\sim\mathcal L(K)$ and $m\sim\log K/\mathcal L(K)$.
This gives $W(K)\gtrsim\sqrt{mL_*}\gtrsim G(K)$. A single nonzero
coefficient handles the remaining finite range of $K$, completing
Theorem~\ref{main}.

\section{Weights on positions and frequencies}\label{weightssection}
\subsection{Position weights}
We first prove the RC assertion of Theorem~\ref{rc}. Assume
$W(n)^2\lesssim_w w(n)$ and list any distinct positive frequencies in
any order. Let $a_j$ denote the coefficient at position $j$, where
$\sum_jw(j)|a_j|^2<\infty$. Partition the positions into
$$
I_l=\{j:2^l\le W(j)<2^{l+1}\},\quad l\ge0 ,
$$
omitting empty sets. These are finite intervals because $W(1)=1$,
$W$ is nondecreasing by zero extension, and $W(j)\to\infty$ by \eqref{bound}.
Let $b_l^2=\sum_{j\in I_l}|a_j|^2$. We have $\sum_l4^l b_l^2<\infty$ and
hence $\sum_l b_l<\infty$. The complete interval sums are absolutely
summable almost everywhere since their $L^1$ norms are bounded by $b_l$
by orthogonality. Their internal maximal partial sums have weak $L^2$
norm at most $CW(|I_l|)b_l\le C2^{l+1}b_l$ by \eqref{any}. For each
fixed positive threshold the exceptional measures are summable in $l$.
Borel--Cantelli applied to thresholds $1/h$, $h\ge1$, now gives convergence.

Conversely suppose $w(n)/W(n)^2$ has lower limit zero.
Starting with $m_0=0$, choose $n_k$ successively so large that
$$
n_k\ge4(m_{k-1}+2),\quad w(n_k)\le 4^{-k}W(n_k)^2 .
$$
Set $l_k=\lfloor n_k/4\rfloor$, $m_k=m_{k-1}+l_k$. Then $2m_k+1\le n_k$
and $W(l_k)\gtrsim W(n_k)$ by \eqref{short}. On the consecutive positions
$(m_{k-1},m_k]$ permute the frequencies of the same interval in the order
of a list on $\{1,\ldots,l_k\}$ realizing $\lambda\sqrt p\ge W(l_k)/2$
with unit coefficient norm. Draw a nonnegative vector on the list by
Lemma~\ref{costs} with unit costs and multiply it by $k/W(l_k)$.
Its weighted square sum costs at most
$$
k^2w(n_k)/W(l_k)^2\lesssim k^2 4^{-k}
$$
under either weight convention. At each $x$, the probability that some
increment from the start of the block exceeds $c_0 k/2$ in modulus is at
least $c_1$. The common frequency translation leaves this unchanged.
Sample independently between blocks. By Borel--Cantelli for each $x$
and then Fubini, one deterministic choice gives infinitely many such
increments almost everywhere. One endpoint of each increment has modulus
at least half its size, proving unboundedness. The blocks exhaust the
positive integers. The bound $2m_k+1\le n_k$ also permits insertion of
frequency zero once and one negative frequency after each positive one,
all with coefficient zero, for the two-sided position convention.

This proves the RC criterion and hence its explicit consequence by
\eqref{bound}. In particular $\log^{2-\delta}(2+n)$ fails for every
$\delta>0$, using domination by $\log(2+n)$ also for $\delta\ge2$.

\subsection{Sufficiency for frequency weights}
For the rest of this section the weight follows the frequency. Recall
$N_j=2^{2^j}$. A sufficient condition for UC is
\begin{equation}\label{weightsuff}
\sum_{j\ge0}\frac{W(N_{j+1})^2}{w(N_j)}<\infty .
\end{equation}
In fact, fix a permutation and let $H_j$ be the maximal prefix modulus
in the induced order on $[N_j,N_{j+1})$, with $E_j$ the weighted energy
there. By \eqref{tweak}, padding with zeros and Cauchy--Schwarz,
$$
\sum_j\|H_j\|_1
\le 2\sum_j W(N_{j+1})\sqrt{E_j/w(N_j)}
\le 2\left(\sum_j E_j\right)^{1/2}
\left(\sum_j W(N_{j+1})^2/w(N_j)\right)^{1/2}<\infty .
$$
Once all frequencies below $N_J$ have appeared, the difference of any two
later partial sums is bounded by $2\sum_{j\ge J}H_j$, which tends to zero
almost everywhere. This allows arbitrary interlacing of the frequency ranges.

\subsection{Insertion at the maximizing prefix}
Karagulyan \cite[Section~10]{K} localized large sums in successive frequency
ranges. Here we need their contributions to add in the integral of a single
maximum. By \eqref{positive}, for each $N\ge2$ there are an order $\rho$ of
$\{1,\ldots,N\}$ and coefficients with $\sum_l|c_l|^2=1$ such that
\begin{equation}\label{weightgain}
F_s(y)=\sum_{l=1}^s c_l e(\rho(l)y),\quad
\int_\T\max_{0\le s\le N}|F_s(y)|\dd y\gtrsim W(N).
\end{equation}

Start with any list of $m$ distinct frequencies in $\{1,\ldots,K\}$,
$K\ge2$, with prefix sums $S_t$, $0\le t\le m$, including $S_0=0$.
The list may be empty. Partition $\T$ into the sets $A_t$ on which
$t$ is the first maximizer of $\Re S_t$. Define
$$
d=16(K+1)^3,\quad
P_t=\one_{A_t}*\mathcal F_d,\quad
\mathcal F_d(x)=\frac1{d+1}\left|\sum_{l=0}^d e(lx)\right|^2 .
$$
Then $P_t\ge0$, $\sum_t P_t=1$, and
\begin{equation}\label{weightpart}
\sum_t\|P_t\|_2^2\le1,\quad \sum_t\int_{A_t}P_t\ge9/16 .
\end{equation}
Indeed, after ignoring repetitions, any two real parts agree at most
$2K$ times, so there are at most $2K\binom{m+1}{2}\le(K+1)^3$ boundary
points. Their neighborhoods of radius $\delta=1/(8(K+1)^3)$ have
total measure at most $1/4$. Outside these neighborhoods the chosen
$P_t$ is at least $3/4$, since
$\mathcal F_d(u)\le1/(4(d+1)u^2)$ for $0<|u|\le1/2$ and the integral
over $\delta<|u|\le1/2$ is at most $1/4$.

Set $r_t=d+(2d+1)t$ and $Q=(K+1)(2d+1)$. For $b>0$ and $N\ge2$
insert immediately after each old prefix $t$ the successive differences
in $s$ of
$$
B_{t,s}(x)=b P_t(x)e(r_tx+\theta_t)F_s(Qx-y_t),\quad 0\le s\le N.
$$
Expand each difference into its single frequencies in any order.
The new frequencies $Q\rho(s)+r_t+l$, $|l|\le d$, lie strictly between
$K$ and $33(K+1)^4(N+1)$. Division by $Q$ recovers $\rho(s)$ and the
remainder determines $t,l$, since
$0\le r_t+l\le Q-1$ and $\lfloor(r_t+l)/(2d+1)\rfloor=t$.
Thus the inserted frequencies are distinct. By Parseval and
\eqref{weightpart}, the sum of the new squared coefficients is
$b^2\sum_l|c_l|^2\sum_t\|P_t\|_2^2\le b^2$.

Choose all $\theta_t,y_t$ independently and uniformly on $\T$.
At $x\in A_t$ the new maximum real part is at least
$$
\Re S_t(x)+\sum_{u<t}\Re B_{u,N}(x)+\max_{0\le s\le N}\Re B_{t,s}(x).
$$
The middle sum has mean zero. For the last term choose the better
of $s=0$ and an index maximizing $|F_s(Qx-y_t)|$. The positive part
of the real part of a uniformly rotated complex number has mean
$1/\pi$ times its modulus. Averaging over $\theta_t$ and $y_t$ gives a
lower bound $c b P_t(x)W(N)$ by \eqref{weightgain}. Integrating and
using \eqref{weightpart} fixes a choice for which the integral of the
maximum real part increases by at least $c' b W(N)$.

\subsection{A permutation with unbounded partial sums}
Write $N_j=2^{2^j}$ for $j\ge0$. Suppose
\begin{equation}\label{weightdiv}
\sum_j W(N_j)^2/w(N_{j+1})=\infty .
\end{equation}
Fix a residue class modulo four on which this series diverges.
Starting with an empty list and any frequency cutoff $K\ge2$,
iterate the insertion for successive sufficiently large $j$ in this
class with $N=N_j$ and $b=W(N_j)/w(N_{j+1})$. Before each insertion
we may take $K\le N_j^{1/8}$, since the new upper bound satisfies
$$
33(K+1)^4(N_j+1)\le1056 N_j^{3/2}\le N_{j+1}=N_{j+4}^{1/8}.
$$
Use $N_{j+1}$ as the next cutoff. For finitely many steps let $H$ be
the sum of their terms in \eqref{weightdiv}. By monotonicity the
weighted energy is at most $H$, while the integral of the maximum
real part is at least $c'H$. Dividing by $\sqrt H$ gives arbitrarily
large $L^1$ maximal norm with energy at most one beyond any cutoff.

Since $\|f\|_1\le2\|f\|_{\wk}$ by integration of the distribution
function, \eqref{weightprob} with $v_l=w(\xi_l)$ now gives a finite
list beyond any cutoff whose random nonnegative coefficients of energy
at most one yield a maximum greater than any prescribed threshold with
probability at least $c_1$ at every fixed $x$. Use threshold $2^k k$
in block $k$, $k\ge1$. Start after frequencies $1,2$, both with
coefficient zero. In each block place the list first and append any
skipped frequencies up to its largest one with zero coefficients.
Use that largest frequency as the next cutoff. This gives a permutation.
Sample the blocks independently and scale block $k$ by $2^{-k}$.
The total weighted energy is at most $\sum_k4^{-k}$. At each fixed $x$,
almost surely infinitely many blocks have a prefix increment of modulus
greater than $k$ by Borel--Cantelli. At least one global partial sum
at the ends of each such increment has modulus greater than $k/2$.
Fubini gives a deterministic choice with unbounded partial sums almost
everywhere.

\subsection{The critical weight}
The preceding construction proves that every UC-multiplier satisfies
$$
\sum_{j\ge0} W(N_j)^2/w(N_{j+1})<\infty .
$$
If $w(N_{j+1})\lesssim_w w(N_j)$, monotonicity and a shift of index
make this series and \eqref{weightsuff} equivalent in convergence to
\eqref{regular}. This finishes the proof of Theorem~\ref{rc}.

By Theorem~\ref{main}, $W(N_j)^2\gtrsim4^j/\log(2+j)$ for large $j$.
Shifting the index in the necessary series and using monotonicity gives
$$
\sum_{n\ge3}\frac{\log n}{n w(n)\mathcal L(n)}
\lesssim \sum_{j\ge0}\frac{4^j}{w(N_j)\log(2+j)}<\infty .
$$
Indeed $\mathcal L(n)\sim\log(2+j)$ and $w(n)\ge w(N_j)$ on
$[N_j,N_{j+1})$, and the sum of $\log n/n$ there is $O(4^j)$.
Thus divergence in \eqref{necessary} forces \eqref{weightdiv} and
gives the stated nonnegative counterexample.

For $w(n)=(\log n)^2(\log\log n)^\gamma$ at large $n$, the integral
test and $t=\log\log n$ reduce \eqref{necessary} to the convergence of
$$
\int^\infty\frac{\dd t}{t^\gamma\log t}.
$$
The integral diverges for every $\gamma\le1$, including equality.
For $\gamma>1$, \eqref{bound} gives
$W(N_{j+1})^2/w(N_j)\lesssim_\gamma j^{-\gamma}$ for all sufficiently
large $j$. Now \eqref{weightsuff} proves sufficiency and completes the
proof of Theorem~\ref{uc}.

\section{Equal coefficients and multi-frequency operators}\label{equal}
\subsection{A phase with varying entropy}
We next balance the coefficient sizes by the phase construction
of Wang \cite[Section~5.1]{Wang}. We translate $y$ by a function of
extra torus variables to compensate for the factor $1/d$. The matrix in Theorem~\ref{matrix} enters
through \eqref{tbig} and \eqref{tvar}.

For $\theta\in\T$ let $\varphi_\theta$ equal one on the first half
of the circle and $i e(\theta)$ on the second. Its squared Fourier
coefficients form the probability distribution
$$
p_\theta=t_\theta\delta^{(0)}+(1-t_\theta)Q,\quad
t_\theta=|1+i e(\theta)|^2/4.
$$
Indeed $\varphi_\theta$ is a linear combination of $1$ and $\epsilon$,
whose Fourier supports are disjoint. Write $\mathcal H(\theta)$ for
the entropy of $p_\theta$ and $\mathcal H_Q$ for that of $Q$. With
$\mathfrak h(t)=-t\log t-(1-t)\log(1-t)$,
$$
\mathcal H(\theta)=\mathfrak h(t_\theta)+(1-t_\theta)\mathcal H_Q,
\quad
\Delta=\mathcal H(0)-\int_\T\mathcal H(\theta)\dd\theta>0.
$$
The strict inequality follows by strict concavity of $\mathfrak h$,
since $t_\theta$ is nonconstant and has mean $t_0=1/2$.
The function $\mathcal H$ is bounded and Lipschitz near zero.
The mixture formula and the second moment bound for $Q$ used in
\eqref{tvar} give $\sup_\theta\sum_j p_\theta(j)\log^2 p_\theta(j)<\infty$.

Let $J=\log_2 d_+=2m+D$, $a=2\log 2/\Delta$ and
$l_j=\lfloor aj\rfloor-\lfloor a(j-1)\rfloor$.
Take independent uniform parameters $U_{jl}\in[0,1]$ and extra circle
variables $z'_{jl}$, $1\le j\le J$, $1\le l\le l_j$. Define
$$
\Phi(z')=\prod_{j,l}\varphi_0(z'_{jl}),\quad
V(z')=\sum_{j,l}2^{-j}U_{jl} b(z'_{jl}).
$$
Let $a_{d,\zeta}$ be the Fourier coefficients of $\Phi e(dV)$.
Given $U$, their squared moduli form the product of the laws
$p_{d2^{-j}U_{jl}}$. Sample $U$, then $\zeta$ from this product.
The summands of $Y_d=-\log |a_{d,\zeta}|^2$ are independent even in
the joint experiment, since each comes from a separate pair of
parameter and frequency coordinates. Their second moments are uniformly
bounded. Hence
\begin{equation}\label{eqmean}
\E Y_d=\lfloor aJ\rfloor\mathcal H(0)-2\log d+O(1),
\quad \E(Y_d-\E Y_d)^2\lesssim J.
\end{equation}
For the mean, if $j\le\lfloor\log_2 d\rfloor$, the average entropy
of that coordinate is $\int_\T\mathcal H+O(2^j/d)$ by periodicity.
At larger $j$ it is $\mathcal H(0)+O(d2^{-j})$.
The errors are summable since $l_j=O(1)$. The reduction from
$\lfloor aJ\rfloor\mathcal H(0)$ is therefore
$\Delta\lfloor a\lfloor\log_2 d\rfloor\rfloor+O(1)=2\log d+O(1)$.

\subsection{A common center for the logarithms}
Consider the ordered sums
\begin{equation}\label{eqjoint}
H_x\Phi(z')T_t(x,y+V(z')) .
\end{equation}
For each $U,z'$ the change of $y$ preserves Haar measure and
$|\Phi(z')|=1$. Thus the maximal modulus has the distribution
used in \eqref{tbig}. The frequency and coefficient with index
$\iota=(n,d,\lambda,\zeta)$ are
$$
(n+\tau_\lambda,d,\lambda,\zeta),\quad
c_\iota=h_\lambda a_{d,\zeta}/d .
$$
The index is recovered from the frequency, so the orthogonality
of the groups and the squared norm $L_*$ are preserved.

Under the probability law $|c_\iota|^2/L_*$, the denominator $d$
has probability $1/(L_*d)$. Given $d$, the numerator $n$ is uniform
in $\{1,\dots,d\}$, and the two independent auxiliary indices have
the laws just computed. The term $2\log d$ in $-\log|c_\iota|^2$
cancels the $d$-dependence of the mean in \eqref{eqmean}.
Set $A_*=A_H+\lfloor aJ\rfloor\mathcal H(0)=O(D)$.
By \eqref{tvar}, \eqref{eqmean} and $J\lesssim D$, averaging in $U$
allows a choice with
\begin{equation}\label{eqvariance}
\sum_\iota |c_\iota|^2
\left(1+\frac{(-\log |c_\iota|^2-A_*)^2}{D}\right)\lesssim L_* .
\end{equation}

Discard the terms with $-\log|c_\iota|^2>A_*+D$. They have squared
norm $O(L_*/D)$ and the retained list has length at most
$L_*\exp(A_*+D)\le\exp(C_0D)$ on increasing $C_0$ if necessary.
There are still at most $d_+^2$ orthogonal groups in \eqref{eqjoint},
so \eqref{mr} bounds the discarded maximal sum in $L^2$ by $O(D)$
as in Section~\ref{transfer}. The finite list in slope
order thus has maximal weak norm at least $cL_*\sqrt m$.

\subsection{Layer widths and the exponent}
For $1\le H\le\sqrt D$ separate the retained coefficients into
layers $c^{(j)}$ by
$$
jH\le-\log|c_\iota|^2-A_*<(j+1)H,\quad j\in\Z .
$$
Write $n_j$ for the size of a layer and $m_j$ for its squared norm.
For a nonempty layer,
$\sqrt{n_j}\|c^{(j)}\|_\infty\le e^{H/2}\sqrt{m_j}$.
By \eqref{eqvariance} and Cauchy--Schwarz,
\begin{equation}\label{eqlayers}
\sum_j\sqrt{m_j}
\le \left(\sum_j(1+j^2H^2/D)m_j\right)^{1/2}
\left(\sum_j(1+j^2H^2/D)^{-1}\right)^{1/2}
\lesssim \sqrt{L_*}\sqrt{1+\sqrt D/H}.
\end{equation}
Indeed $|j|H\le|-\log|c_\iota|^2-A_*|+H$ on the layer and the
second sum is bounded by integral comparison.

A prefix induces a prefix in each layer. Use $H=1$ and the
bounded-coefficient estimate of Section~\ref{finite} on these
induced lists. Summing by \eqref{tweak} and \eqref{eqlayers} gives
$$
L_*\sqrt m\lesssim P_1(K)\sum_j\sqrt{m_j}
\lesssim P_1(K)\sqrt{L_*}\,D^{1/4}.
$$
For $4/3\le p\le2$ take $r=p/(p-1)$, $\theta=1/p-1/2$ and
$H=\min(\sqrt D,1/\theta)$, with $1/0=+\infty$. Then
$$
n_j^\theta\|c^{(j)}\|_r
\le n_j^\theta\|c^{(j)}\|_\infty^{1-2/r}m_j^{1/r}
\le e^{H\theta}\sqrt{m_j}\le e\sqrt{m_j}.
$$
The transposition estimate of Section~\ref{finite} gives a weak
norm at most $CP_p(K)\sqrt{m_j}$ on each layer, uniformly in $p$.
Using \eqref{tweak} and \eqref{eqlayers} again yields
$$
L_*\sqrt m\lesssim
P_p(K)\sqrt{L_*}\sqrt{1+\theta\sqrt D}.
$$
With the choice of $m$ at the end of Section~\ref{transfer},
$L_*\sim D\sim\log K$ and $m\sim\log K/\mathcal L(K)$.
This proves Theorem~\ref{equalbound} for large $K$.
For bounded $K$ the first term alone gives $P_p(K)\ge K^{-1/2}$,
so the constants can be chosen for the full range.

\subsection{The moving and fixed windows}
Let $0<c<1/100$ and let $\phi$ be smooth, equal to one on $[-c,c]$
and supported on $[-2c,2c]$. For $|\lambda|\le c$ consider
$$
m_\lambda^{\rm mov}(\eta)=\one_{\eta<\lambda}\phi(\eta-\lambda),
\quad m_\lambda^{\rm fix}(\eta)=\one_{\eta<\lambda}\phi(\eta).
$$
For $K$ real centers $\vartheta_j$ separated by at least one, set
$$
C^\nu_\Theta f(x)=\sup_{|\lambda|\le c}
\left|\int_\R\sum_{j=1}^K m^\nu_\lambda(\xi-\vartheta_j)
\widehat f(\xi)e(x\xi)\dd\xi\right|,
\quad \Gamma^\nu_p(K)=\sup_\Theta\|C^\nu_\Theta\|_{L^p\to L^p}.
$$
Here $\widehat f(\xi)=\int_\R f(x)e(-x\xi)\dd x$.
For the moving window the support lies in $|\eta|\le3c$.
The wider cutoff in \cite[Section~5, Problem~7]{Krause} equals one on
$[-5c,5c]$, hence on the support of this multiplier. We also consider
the fixed smooth window, keeping the same moving sharp cutoff.

\begin{corollary}\label{car}
For $K\ge2$, either choice of window and each $1<p<2$,
$$
\Gamma^\nu_p(K)\gtrsim_p K^{1/p-1/2}\frac{(\log K)^{3/4}}{\sqrt{\mathcal L(K)}}.
$$
For $4/3\le p\le2$ the factor $(\log K)^{3/4}/\sqrt{\mathcal L(K)}$
can be replaced by the right side of \eqref{near}, with an absolute implied constant.
The lower bounds hold with distinct residues modulo one and a
common prime denominator comparable to $K$ for fixed $c$.
\end{corollary}
\begin{proof}[Proof of Corollary~\ref{car}]
We use the transfer of Wang \cite[Section~5.5]{Wang}, retaining
the full $p$-norm. Given an ordering $\sigma$ of
$\{0,\ldots,K-1\}$, take a prime $8K/c<Q_0<16K/c$ by Bertrand's
postulate. Let
$$
\vartheta_j=2\sigma(j)-j/Q_0\quad(1\le j\le K),
\quad
\lambda_l=(l+1/2)/Q_0\quad(0\le l\le K).
$$
The centers are separated by more than one. Each has reduced
denominator $Q_0$, and the residues modulo one are distinct.
All shifts belong to $[-c,c]$. Choose a nonzero Schwartz function
$w$ with Fourier support in $[-1,1]$. For $R>4Q_0$ take
$$
f_R(x)=w(x/R)\sum_{n=0}^{K-1} e(2nx).
$$
Only the packet at $2\sigma(j)$ can meet the window about
$\vartheta_j$. Its relative frequency lies in
$j/Q_0+[-1/R,1/R]$, where both smooth factors are one at each
$\lambda_l$. The strict cutoff selects the packet exactly when
$j\le l$. This realizes $|w(x/R)|M_{\sigma,\one}(2x)$ as a lower
bound for the maximal output in either case.

Divide the input and output norms by $R^{1/p}$ and let $R\to\infty$.
Periodic averaging is valid by approximating the continuous periodic
factors raised to power $p$ uniformly by trigonometric polynomials
and using the Riemann--Lebesgue lemma for $|w|^p$. The common
factor $\|w\|_p$ cancels. Maximizing over $\sigma$ gives
$$
\Gamma^\nu_p(K)\ge
\frac{\sqrt K P_p(K)}{\|\sum_{n=0}^{K-1}e(nx)\|_p}
\gtrsim_p K^{1/p-1/2}P_p(K).
$$
The last bound follows by integrating the $p$th power of
$\min(K,(2\operatorname{dist}(x,\Z))^{-1})$. The constant is
uniform for $4/3\le p\le2$. Apply $P_p\ge P_1$ and the bound
uniform up to two in Theorem~\ref{equalbound}.
\end{proof}

For each fixed $1<p<2$, this improves the factor $(\log K)^{1/4}$
in \cite[Theorem~1.1]{Wang}. At $p=2$ the point of the estimate is
its uniformity as $p$ approaches two. For the operator norm at two,
the stronger lower bound $\log K$ follows by allowing arbitrary packet
coefficients of unit square sum, as in \cite[Remark~5.3]{Wang}.
Indeed the same averaging gives the strong $L^2$ norm of the maximal
rearranged sum, to which \cite[Theorem~1.1]{K} applies.

\subsection{A fixed-height jump lower bound}\label{sec:jump}
For a finite set $\Theta$ of $K$ frequencies let $P_j$ be Fourier
projection onto the $2^{-j}$ neighborhood of $\Theta$. On $\R$ use
$\Theta\subset\R$ and all $j\in\Z$. On $\Z$ use $\Theta\subset\T$,
circular distance and $j\ge1$. For a scalar sequence $Y$ let
$N_\lambda(Y)$ be the supremum of $m$ for which there are
$j_0<\cdots<j_m$ with $|Y_{j_i}-Y_{j_{i-1}}|>\lambda$ at each step.
In each setting let $J(K)$ be the least constant uniform in the
centers such that
$$
\sup_{\lambda>0}\|\lambda\sqrt{N_\lambda(P_j f)}\|_2
\le J(K)\|f\|_2 .
$$
The supremum is outside the norm. We use the Fourier transform with phase
$e(-x\xi)$ and the corresponding Fourier series convention on $\Z$.
Bourgain \cite[p.~18, after (4.3)]{B}
asked about frequency dependence in the strong maximal estimate.
The Bourgain problems project \cite{P} reports a sharp logarithmic
strong estimate and describes a transfer using rearranged partial
sums. The project also reports an $O(\log K)$ upper bound for the jump inequality.
Our lower bound uses one jump, by the frequency separation method of
\cite{BKO}. We include the argument, which is independent of the upper bounds.

\begin{corollary}\label{jump}
In both settings and for every $K\ge2$,
$$
J(K)\gtrsim W(K)\gtrsim G(K) .
$$
On the line the centers can be taken at pairwise distance at least
one and the radii at most $1/32$.
\end{corollary}
\begin{proof}
By \eqref{positive} choose coefficients $a_k$ with $\sum_{k=1}^K |a_k|^2=1$,
a permutation $\sigma$ and $\alpha=c_*W(K)$ such that the maximal
sum $H(x)=\max_{b\le K}|\sum_{k=1}^b a_k e(\sigma(k)x)|$
satisfies $p=|\{H>\alpha\}|\ge1/2$.
Set
$$
r_k=2^{k-K-5},\quad \theta_k=2\sigma(k)+3r_k/4.
$$
Choose a bandlimited Schwartz function $w_0$ on $\R$ of unit $L^2$ norm
with $|w_0|\ge c>0$ on $[0,1]$. This is possible by dilating a fixed
bandlimited Schwartz function nonzero at the origin and normalizing it.
For an integer $R$ large enough the function $w(x)=R^{-1/2}w_0(x/R)$
has Fourier support in $[-r_1/8,r_1/8]$. Use
$$
f(x)=w(x)\sum_k a_k e(2\sigma(k)x).
$$
Its norm is one by disjointness of the translated Fourier supports.
The centers have pairwise distance at least $2-3/128>1$.
The $k$th packet has distance
between $5r_k/8$ and $7r_k/8$ from its center and is far from all
other centers. Since $5r_{b+1}/8=5r_b/4>r_b$ for $b<K$, projection
at radius $r_b$ retains exactly the terms $k\le b$. Projection at
radius $r_1/2$ is zero.
On a set of measure $R p$ in $[0,R]$ there is a jump exceeding
$c\alpha/\sqrt R$, by considering $H(2x)$. Although the radii decrease with the index $j$, the zero projection comes
last and gives the second endpoint of the jump in every case.

On $\Z$ divide centers and radii by a power of two $M>8K$.
Replace $w$ by the samples of $(MR)^{-1/2}w_0(x/(MR))$ and the
carrier frequencies by $2\sigma(k)/M$. The unmodulated spectrum
is supported in $[-r_1/(8M),r_1/(8M)]$. All the translated supports and centers
lie in $(0,1/2)$ with mutual distances between packets larger than $1/M$.
For a function with spectrum in $(-1/2,1/2)$ its samples at integers are
the Fourier coefficients, up to index reversal, of that spectrum on the
unit interval. Parseval thus gives norm one for the sampled sum, and the
same dyadic projections, with indices shifted by $\log_2 M$, select exactly
the same initial segments. No interval used in this selection wraps around zero.
On $0\le n<MR$ the relevant fraction is the proportion of the
grid $2n/M\bmod1$ in $\{H>\alpha\}$. Each of the $M/2$ equally spaced
points occurs $2R$ times. The open set $\{H>\alpha\}$ contains a finite disjoint union of arcs of measure
arbitrarily close to $p$. The grid proportions converge to the length of this
finite union, so the lower limit of the original proportions is at least $p$. Thus for sufficiently large
$M$ at least $MRp/2$ samples give a jump exceeding
$c\alpha/\sqrt{MR}$. In both cases the squared jump constant is at
least a fixed multiple of $\alpha^2p$.
\end{proof}

\appendix
\section{The independent block model}\label{sec:model}
\subsection{The family and its truncation}
We give the comparison with the independent blocks of the first version.
In the character sum of Section~\ref{transfer} take $d_0=d_1=D\ge2$
and any partition $q_1+\cdots+q_M=D$ into positive integers. Use a
block diagonal $A_0$ whose $j$th block is upper bidiagonal of size $q_j$
with ones on the diagonal and superdiagonal. In the indexing
$\mathcal I=\{(j,s):1\le j\le M,\ 1\le s\le q_j\}$ let $A_i$ have its
only nonzero entry at $(i,i)$ for $i\in\mathcal I$. Use arbitrary fixed
integer translations $\nu_i$ and independent uniform coordinates
$\omega=(u,v,z)$. Each block loses rank precisely when at least one
diagonal bit changes, and the loss is then one. Indeed its determinant
is the product of its diagonal entries, while the minor on the first
$q_j-1$ rows and last $q_j-1$ columns is unit lower triangular, with
the empty determinant understood as one. Thus the nullity $h$ counts
changed blocks, which are independent conditional on $x$.

Use $T_t$ from \eqref{slope}, now allowing $1\le d_-\le d_+\le 2^{3D}$
with $L=\sum_{d=d_-}^{d_+}1/d\ge1$. For the auxiliary Fourier index
$\lambda=(\alpha,\beta,\gamma)\in\Z^{3D}$ retain only the terms with
$\prod_{j=1}^{3D}(1+|\lambda_j|)\le e^{12D}$, obtaining $\widetilde H_x$.
For one coordinate with law $Q$ from Section~\ref{transfer}, the moment
of $(1+|\ell|)^{1/2}$ is bounded by
$$
\frac{8\sqrt2}{\pi^2}\sum_{\ell\ge1}\ell^{-3/2}
\le\frac{24\sqrt2}{\pi^2}<4 .
$$
The bound also holds for the mixture with a mass at zero.
Independence under the squared coefficient law and Markov's inequality
give discarded mass at most $e^{-6D}4^{3D}<e^{-D}$. Hence
\begin{equation}\label{tail}
\sup_x\E_\omega |H_x-\widetilde H_x|^2\le e^{-D},\quad
(1-e^{-D})L\le\|\widetilde H_x T_1\|_2^2\le\|H_x T_1\|_2^2=L .
\end{equation}
The number of retained terms is at most
$e^{24D}(\sum_{\ell\in\Z}(1+|\ell|)^{-2})^{3D}\le e^{27D}$.
It is at least $18^D$, since the $\alpha,\beta$ coordinates may
take $0,1,-1$ and the $\gamma$ coordinates may take $1,-1$.
This gives a lower bound on the number of frequencies needed for an
injective projection of this particular truncation.

For $F_x=H_x$ or $F_x=\widetilde H_x$, let
$$
\mathcal M(F,T)=
\frac{\|\max_{0\le t\le1}|F_xT_t(x,y)|\|_{\wk}}{\|F_xT_1(x,y)\|_2}.
$$
Both norms are taken on $\T^{3D+2}$ with variables $(x,y,\omega)$.

\begin{theorem}\label{model}
For each choice of $F_x$,
$$
\sup\mathcal M(F,T)\sim \frac{D}{\sqrt{\log(2D)}} .
$$
The supremum runs over the partitions of $D$, integer translations and
intervals $[d_-,d_+]$ specified above.
\end{theorem}

The upper bound concerns the product measure and sums taken at the ends
of groups of equal slopes. It does not bound $W(K)$ on the circle.
The matrix in Theorem~\ref{matrix} lies outside this family.

\subsection{The distribution of the nullity}
A single weak threshold tests different values of the nullity $h$ on
different intervals in $x$. We first bound the sum of the largest
interval averages of the individual probabilities $\PP_z(h=r)$.
For an interval $I$ write $\E_I$ and $\PP_I$ for expectation and
probability with respect to normalized Lebesgue measure on $I$.

\begin{lemma}\label{atoms}
With the preceding choices of block sizes and translations, set
$$
b_r=\sup_{a>0}\E_{[a,2a]}\PP_z(h=r),\quad 0\le r\le D,
$$
where the dependence on $x$ is extended periodically to $\R$. Then
$$
\sum_{r=0}^D b_r\lesssim \frac{D}{\log(2D)} .
$$
\end{lemma}
\begin{proof}
For fixed $x$ the probability that block $j$ keeps full rank is
$$
p_j(x)=\prod_{s=1}^{q_j} g_{\nu_{j,s}}(x),
\quad g_\nu(x)=1-2\dist(\nu x,\Z).
$$
For every $I=[a,2a]$ with $a>0$ and every integer $\nu$,
$\E_I g_\nu^{-1/2}\le C$. In fact, if $|\nu|a\le1/8$ then
$g_\nu\ge1/2$ on $I$. Otherwise the substitution $t=|\nu|x$ gives
the average of the periodic function $(1-2\dist(t,\Z))^{-1/2}$
over an interval of length at least $1/8$. Such averages are bounded
by a constant times the integral over a period, which is finite.
H\"older's inequality and Markov's inequality now give
\begin{equation}\label{smallp}
\E_I p_j^{-1/(2q_j)}\le C,
\quad
\PP_I(p_j<D^{-1/4})\le C\exp\left(-\frac{\log D}{8q_j}\right).
\end{equation}

Reorder the blocks so that $q_1\ge\cdots\ge q_M$. Then $q_j\le D/j$.
Write $A_D=D/\log D$ and let $\mathcal B(x)=\{j:p_j(x)<D^{-1/4}\}$.
If $r\ge A_D$ and $|\mathcal B(x)|>r/4$, at least $r/8$ of its
indices are greater than $r/8$. By \eqref{smallp},
\begin{equation}\label{few}
\PP_I(|\mathcal B(x)|>r/4)
\le \frac{8C}{r}\sum_{j>r/8}e^{-j/(8A_D)}
\lesssim e^{-c r/A_D}.
\end{equation}
Indeed the sum is at most
$e^{-r/(64A_D)}(1-e^{-1/(8A_D)})^{-1}\lesssim A_De^{-r/(64A_D)}$,
and $A_D\le r$. This argument does not require independence with respect to $x$.

Fix $x$ outside the event in \eqref{few}. The conditional mean and
variance of $h$ are
$$
\mu=\sum_j(1-p_j),\quad V=\sum_j p_j(1-p_j).
$$
If $\mu<r/2$, Chebyshev's inequality and $V\le\mu$ give
$\PP_z(h=r)\le 2/r$. If $\mu\ge r/2$, then
$$
V\ge D^{-1/4}\sum_{j\notin\mathcal B(x)}(1-p_j)
\ge D^{-1/4}r/4 .
$$
In the latter case Fourier inversion for the integer-valued sum
of independent Bernoulli variables gives
$$
\begin{aligned}
\PP_z(h=r)
&\le\int_{-1/2}^{1/2}\prod_j|p_j+(1-p_j)e(t)|\dd t\\
&\le\int_{-1/2}^{1/2}\exp(-2V\sin^2(\pi t))\dd t
\lesssim V^{-1/2}.
\end{aligned}
$$
Indeed, the squared modulus of the $j$th factor is
$1-4p_j(1-p_j)\sin^2(\pi t)$, and $|\sin(\pi t)|\ge2|t|$ on the
interval of integration. Averaging in $x$ and applying \eqref{few}
yields
$$
b_r\lesssim e^{-c r/A_D}+r^{-1}+D^{1/8}r^{-1/2}
\quad(r\ge A_D).
$$
For $r<A_D$ use $b_r\le1$. Summing gives a bound of order at most
$A_D+\log D+D^{5/8}\lesssim A_D$, as desired.
\end{proof}

\begin{proposition}\label{fiber}
Uniformly over the block sizes and the translations,
\begin{equation}\label{fiberbound}
\sup_{\lambda>0}\lambda^2
\int_0^{1/8} x\,\PP_\omega(|H_x|>\lambda x)\dd x
\lesssim \frac{D}{\log(2D)} .
\end{equation}
\end{proposition}
\begin{proof}
Fix $\lambda>0$ and set $a_r=\min(1/8,2^r/\lambda)$. By \eqref{tranklaw}
the expression under the supremum equals
$$
\sum_{r=0}^D\lambda^2 4^{-r}
\int_0^{a_r}x\,\PP_z(h=r)\dd x .
$$
On $[2^{-\ell-1}a_r,2^{-\ell}a_r]$ the integral is bounded by
$4^{-\ell}a_r^2 b_r$. Sum over $\ell\ge0$ and use
$\lambda^2 4^{-r}a_r^2\le1$. Lemma~\ref{atoms} bounds the resulting
sum by $CD/\log(2D)$.
\end{proof}

\subsection{The estimate on the product torus}
\begin{proof}[Upper bound in Theorem~\ref{model}]
We first prove the upper bound for $H_x$. Represent both $x$ and $y$
in $[-1/2,1/2)$. For $0<|x|\le1/8$ and $|y|\le2|x|$, the geometric
sum in \eqref{slope} gives $\max_t|T_t|\lesssim L/|x|$. For each
$x$ in this range the $y$-interval has length $4|x|$, and the
distribution of $|H_x|$ is even in $x$ by the formula for $p_j$.
Thus Proposition~\ref{fiber}, with the threshold divided by a constant
multiple of $L$ in \eqref{fiberbound}, bounds the squared weak norm of
$\max_t|H_x T_t|$ on this region by $CL^2D/\log(2D)$.

When $|x|\ge1/8$, we have $\max_t|T_t|\lesssim L$. It remains to
consider $0<|x|<1/8$ and $|y|>2|x|$. Write
$P(y)=\sum_{d=d_-}^{d_+}e(dy)/d$. The bound
$|e(-\{td\}x)-1|\lesssim |x|$ in the geometric sum gives
$$
T_t(x,y)=\frac{e(x)}{1-e(x)}(P(y)-P(y+tx))+O(L).
$$
Along the segment from $y$ to $y+tx$, every point $s$ has distance
at least $|y|/2$ from $\Z$. Consequently
$$
|P'(s)|=2\pi\left|\sum_{d=d_-}^{d_+}e(ds)\right|
\lesssim \min(d_+,|y|^{-1}).
$$
Since $\E_\omega |H_x|^2=1$, the squared strong norm over the two
remaining regions is at most
$$
C L^2+C\int_0^{1/2} y\min(d_+^2,y^{-2})\dd y
\lesssim L^2+1+\log d_+ .
$$
For the integral we used that the $x$-section at fixed $y$ has length
at most $|y|$ and split at $1/d_+$ if this point lies in the interval.
Adding the distribution estimates on the disjoint regions and dividing by
$\|H_xT_1\|_2^2=L$ gives
$$
\mathcal M(H,T)^2
\lesssim \frac{LD}{\log(2D)}+L+\frac{1+\log d_+}{L}
\lesssim \frac{D^2}{\log(2D)}
$$
since $1\le L\lesssim D$ and $\log d_+\lesssim D$.

To pass to $\widetilde H_x$, apply the Menshov--Rademacher
inequality to the at most $d_+^2$ frequencies of \eqref{slope}. Since
$T_t$ depends only on $x,y$, \eqref{tail} gives
$$
\|\max_t|(H_x-\widetilde H_x)T_t|\|_2^2
\le e^{-D}\|\max_t|T_t|\|_2^2
\lesssim e^{-D}(1+\log d_+)^2 L\lesssim L.
$$
The weak bound follows by splitting the threshold in half and using
\eqref{tail}.
\end{proof}

\subsection{The matching lower bound}
\begin{proof}[Lower bound in Theorem~\ref{model}]
First let $m$ be large and take $B=2^m$, $q=\lceil8\log_2(m+1)\rceil$
and $D=mq$. Use $m$ blocks of size $q$ and the interval
$[B^2,B^2 2^D]$, which is admissible since $m\le D$. Choose the shifts
$\nu_{j,s}$ independently and uniformly from $\{0,\ldots,2^{m-j}-1\}$.
We verify that for $0\le k\le\lfloor m/2\rfloor$ and
$2^k/B\le x<2^{k+1}/B$,
$$
\PP_{z,\nu}(|h-(k+\log_2 q)|\le C)\ge1/2
$$
with an absolute $C$.

For a coordinate in the $j$th block let $R=2^{m-j}$.
For a fixed shift $s$, the symmetric difference of $[1/2,1)$ and its
translate has length $2\dist(s,\Z)$. Averaging over the random shift gives
$$
\rho_j=\frac1R\sum_{\ell=0}^{R-1}
2\dist(x\ell,\Z).
$$
For $j<m$ this is comparable to $\min(1,Rx)$.
For $Rx\le1/2$ it equals $(R-1)x$. For $Rx>1/2$ the mean of
$2\dist(t,\Z)$ on $[0,Rx]$ is at least $1/4$. For lengths
between $1/2$ and one use the first half-period, and for lengths
at least one use complete periods. The left Riemann sum differs
from that mean by at most $2x\le4B^{-1/2}$. In particular
$\rho_j\ge1/5$ when $j\le k$ for large $m$. The last block has
$\rho_m=0$.

Set $a_*=k+\log_2 q<m-1$. Compare the actual set of changed blocks
with $\{j:j\le a_*\}$, whose cardinality differs from $a_*$ by less than one. For $j\le k$ the probability of no change
is at most $\exp(-q/5)$ by independence within each block.
For $k<j\le a_*$ it is at most $\exp(-c2^{a_*-j})$.
For $j>a_*$ the probability of any change is at most
$q\rho_j\lesssim 2^{a_*-j}$. Summing the three bounds gives a
bounded expected cardinality of the symmetric difference. Indeed the three sums are
at most
$$
m e^{-q/5}+\sum_{s\ge0}\exp(-c2^s)+C\sum_{s\ge0}2^{-s},
$$
after adjusting absolute constants for the fractional part of $a_*$.
The first term is bounded since $q\ge8\log_2(m+1)$.
Markov's inequality now gives the desired probability.

For each such $x$, \eqref{tranklaw} gives
$\PP_{z,\nu,u,v}(|H_x|\ge c B q x)\gtrsim(Bqx)^{-2}$.
Combining this with \eqref{peak} and integrating over the $y$-arcs
of length $x/2$ gives
$$
\E_\nu|\{\max_t|H_x T_t|>c' L B q\}|
\gtrsim\frac1{B^2q^2}\sum_{k=0}^{\lfloor m/2\rfloor}
\int_{2^k/B}^{2^{k+1}/B}\frac{\dd x}x
\gtrsim\frac{m}{B^2q^2}.
$$
Choose a realization retaining at least this measure. Dividing by
$\|H_x T_1\|_2=\sqrt L$, we get
$\mathcal M(H,T)\gtrsim\sqrt{Lm}\sim D/\sqrt{\log(2D)}$.

For general large $D$, choose the largest $m$ such that
$D'=m\lceil8\log_2(m+1)\rceil\le D$. Then $D'\sim D$, since the
ratio of successive such integers tends to one. Use the construction
for $D'$, including its interval of $d$'s, and append $D-D'$ blocks
of size one with translation zero. These blocks keep full rank,
so \eqref{tranklaw} gives exactly the same distribution of $|H_x|$ at
each $x$. The truncation estimate in the upper bound, with the full dimension
$D$, transfers the lower bound to the truncated factor as well.
Indeed, if $A$ denotes the chosen height and $p$ its strict superlevel measure,
then $A^2p\gtrsim L(D')^2/\log(2D')$. Chebyshev's inequality bounds the loss
at threshold $A/2$ by $CL/A^2=o(p)$ as $D'\to\infty$. For bounded $D$ take $d_-=d_+=1$ and zero
translations. Then $|H_x|=1$ and the measure of
$\{|\widetilde H_x|\le1/2\}$ is at most $4e^{-D}\le4e^{-2}<1$
by \eqref{tail}. Thus both examples give a positive absolute lower bound
on this finite range after decreasing the constant.
\end{proof}

\begin{remark}
A partial sum ending between complete packets $(n,d)$ of the same
slope differs from the preceding group endpoint by at most $L|F_x|$,
since for each $d$ there is at most one $n$ of that slope. This
does not change the order in Theorem~\ref{model}. For the truncated
example with $d_-=B^2$, one can also order the auxiliary
frequencies in the same way within every packet. The maximum additional
error from a partial packet is then bounded by $B^{-2}$ times the
maximal partial sum of $\widetilde H_x$ in this order. Its $L^2$
norm is $O(B^{-2}D)$ by the Menshov--Rademacher inequality and the
bound $e^{27D}$ on the number of terms.
\end{remark}

\medskip
\noindent\textbf{AI disclosure.} Codex assisted in developing, checking and writing
the arguments in this research draft. The author takes full responsibility for its contents.

\end{document}